\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{booktabs,array,graphicx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Simultaneous quadratic probes: reconstruction thresholds and marked Poisson limits},pdfauthor={Brice Pouly},pdfsubject={Reconstruction of integers and prediction of deterministic labels from Legendre-symbol observations},pdfkeywords={quadratic characters, squarefree kernels, reconstruction thresholds, marked Poisson laws, Liouville function}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\sfk}{\operatorname{sf}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Pred}{\operatorname{Pred}}
\newcommand{\Uniq}{\operatorname{Uniq}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\fall}[2]{(#1)_{#2}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\numberwithin{equation}{section}

\title{Simultaneous quadratic probes:\\
reconstruction thresholds and marked Poisson limits}
\author{Brice Pouly\\[4pt]
\small With mathematical and editorial assistance from ChatGPT}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We observe a uniformly chosen integer in $[X,2X)$ through the four
Legendre symbols of $n,n+1,3n+1,3n+2$ at each of $k$ randomly chosen
distinct primes congruent to $3$ modulo $8$. Our main arithmetic estimate
compares simultaneous collision probabilities with those of independent
uniform words, in absolute mean at the critical scale. It includes tuples
with deficient square-class rank and permits arbitrary deterministic
binary labels fixed before the primes are sampled. We deduce a threshold
at $k=\log_{16}X$: below it by a diverging additive amount, optimal
identification tends to zero uniformly over panels. In probability over
the panel, the observation becomes independent of the label below the
threshold, and the proportion of origins with a unique observation tends
to one above it by a diverging additive amount.
If $X/16^k\to\rho$ and the positive-label proportion tends
to $\alpha$, the empirical marked occupancy law converges in probability
to independent Poisson laws of means $\rho\alpha$ and $\rho(1-\alpha)$.
Classical occupancy calculations then give explicit identification and
prediction limits. For primes in $(Y/2,Y]$ we treat
$\log\log X=o(\log Y)$, $\log Y=o(\log X)$ by the quadratic large
sieve, and $Y=(\log X)^A$, for each fixed $A>2$, by a prime-character
estimate under the generalized Riemann hypothesis for Dirichlet
$L$-functions. The independently checked zero theorem announced by
Alp\"oge supplies this last hypothesis.
The proof combines square-class separation, the quadratic large sieve
and averaged exponentiation of prime-character estimates. For the
quartic Liouville label, an existing bound on ordinary averages and
fixed-ratio isotopy constrain its mark density outside a set of scales
of logarithmic density zero.
\end{abstract}

\section{What four quadratic observations determine}\label{sec:intro}

Fix a large integer $X$. An unknown integer $n$ lies in
\[
 I_X=[X,2X)\cap\N,\qquad |I_X|=X.
\]
At a prime $p$, we observe four quadratic residues or non-residues:
\begin{equation}\label{eq:forms}
 L_1(n)=n,\quad L_2(n)=n+1,\quad
 L_3(n)=3n+1,\quad L_4(n)=3n+2.
\end{equation}
If none of these values is divisible by $p$, the observation is a word in
$\Gamma=\{-1,+1\}^4$, an alphabet with sixteen letters. A natural first
guess is that $k$ such observations divide the $X$ candidate integers
among $16^k$ possible words. This predicts a threshold near
$\log_{16}X$ observations.

The letters are not independent random bits. They are quadratic
characters of four values attached to the same integer, and
different integers can satisfy square-class relations. The question is
whether these arithmetic dependences alter the predicted threshold or
the occupancy law at that threshold. We prove that they do not, for
the prime ranges specified below. The proof must control rare tuples
with unusually large collision probabilities, as well as typical tuples.

We also attach a deterministic binary label $f_X(n)$ to each origin.
The label is fixed before the observing primes are sampled; it may
depend arbitrarily on $n$ and on $X$. One example is
\begin{equation}\label{eq:liouville}
 C(n)=\prod_{i=1}^4\lambda(L_i(n)),\qquad
 \lambda(m)=(-1)^{\Omega(m)}.
\end{equation}
Here $\Omega(m)$ counts prime factors with multiplicity.
Identifying an origin determines its label. Predicting a label can be
easier: several origins with the same observed word may all have the
same label. The critical law distinguishes these tasks.

\subsection{The experiment and the two prime ranges}

Let
\begin{equation}\label{eq:bank}
 \mathcal P_Y=\{p:Y/2<p\le Y,\ p\equiv3\pmod8\},
 \qquad M=|\mathcal P_Y|.
\end{equation}
Choose an ordered panel $\Pi=(p_1,\ldots,p_k)$ uniformly without
replacement from this set, independently of the unknown origin.
The panel itself is known to the observer. Its order is only a
convenient way of recording the observations.
At a prime dividing at least one of the four forms, use a single
erasure letter $\ast$ for the entire row. Thus
\begin{equation}\label{eq:observation}
 B_\Pi(n)_j=
 \begin{cases}
 \bigl(\leg{L_1(n)}{p_j},\ldots,\leg{L_4(n)}{p_j}\bigr),
       &p_j\nmid\prod_iL_i(n),\\
 \ast,&p_j\mid\prod_iL_i(n).
 \end{cases}
\end{equation}
All decoders may use the full dictionary
$\{(n,B_\Pi(n),f_X(n)):n\in I_X\}$. No running-time restriction
is imposed.

Throughout the paper one of the following assumptions holds:
\begin{enumerate}
\item[\textup{(U)}] \emph{Unconditional range:}
 $\log\log X=o(\log Y)$ and $\log Y=o(\log X)$.
\item[\textup{(G)}] \emph{Polylogarithmic range under GRH:}
 $Y=(\log X)^A$ for a fixed $A>2$, and the generalized Riemann
 hypothesis holds for Dirichlet $L$-functions.
\end{enumerate}
The two hypotheses identify the arithmetic input to each proof.
For (G), the only zero statement used is that zeros in the open
critical strip of Dirichlet $L$-functions lie on its critical line.
The Lean development announced on 20 November 2026 by
Alp\"oge~\cite{AlpogeGRH} includes this statement for every modulus
and every Dirichlet character, as well as its primitive-character
specialization. Sutherland~\cite[statements 3--5]{SutherlandGRH} and
Rubinstein~\cite{RubinsteinGRH} document independent checks of the
formal development. Invoking this external theorem gives the conclusions
below throughout the stated polylogarithmic range. We keep its use
explicit in Lemma~\ref{lem:grh}.
For example, $Y=\exp((\log\log X)^2)$ satisfies (U). The
prime number theorem in the fixed residue class gives
$M\sim Y/(8\log Y)$ in either range.
All logarithms without a subscript are natural. On a discrete
space we use $\TV(\mu,\nu)=\frac12\sum_x|\mu\{x\}-\nu\{x\}|$.
Write
\begin{equation}\label{eq:threshold}
 k_\ast(X)=\log_{16}X=\frac{\log_2X}{4},\qquad
 \alpha_X=X^{-1}|\{n\in I_X:f_X(n)=+1\}|.
\end{equation}
Convergence in probability below always refers to the choice of
the panel. The origin is uniform on $I_X$ when a conditional
observation law or a success probability is defined.

\subsection{Threshold and critical law}

\begin{theorem}[Reconstruction threshold]\label{thm:threshold}
Assume \textup{(U)} or \textup{(G)}, and let $0\le k\le M$ be integers.
For every deterministic sequence of labels $f_X:I_X\to\{-1,+1\}$
chosen before the panel, the following statements hold.
\begin{enumerate}
\item If $k-k_\ast(X)\to-\infty$, then
\begin{equation}\label{eq:independence}
 \TV\!\left(\mathcal L_\Pi(f_X(n),B_\Pi(n)),
       \mathcal L(f_X(n))\otimes\mathcal L_\Pi(B_\Pi(n))\right)
 \xrightarrow{\Prob}0.
\end{equation}
Consequently the optimal label-prediction success probability is
$\max(\alpha_X,1-\alpha_X)+o_{\Prob}(1)$.
In addition, both the optimal identification success probability and
the proportion of origins with a unique word tend to zero uniformly
over all admissible panels.
\item If $k-k_\ast(X)\to+\infty$, the proportion of origins
whose observed word has exactly one preimage tends to $1$ in
probability. In particular, the optimal identification and
label-prediction success probabilities tend to $1$.
\end{enumerate}
Here $\mathcal L_\Pi$ means the law for a uniform origin conditional
on the known panel.
\end{theorem}

In particular the two conclusions hold at any fixed relative distance
below or above $k_\ast$. The statement is for every label fixed
in advance; it does not allow the label to be selected after inspecting
the panel.
The reconstruction statement concerns a uniform origin: above the
threshold, the proportion of origins sharing their word with another
candidate tends to zero in probability. Global injectivity would require
distinct words for every pair of different origins in the catalogue,
a stronger conclusion that is not asserted here.

For the Liouville label, the subcritical success probability is
\begin{equation}\label{eq:baseline}
 \frac{1+|\overline C_X|}{2}+o_{\Prob}(1),
 \qquad \overline C_X=\frac1X\sum_{n\in I_X}C(n).
\end{equation}
No cancellation of this dyadic mean is assumed.
Section~\ref{sec:liouville-scales} bounds it on a set of scales of
logarithmic density one.

For a word $w\in\Gamma^k$, let
\begin{align*}
 N_{\Pi,+}(w)&=|\{n\in I_X:B_\Pi(n)=w,\ f_X(n)=+1\}|,\\
 N_{\Pi,-}(w)&=|\{n\in I_X:B_\Pi(n)=w,\ f_X(n)=-1\}|.
\end{align*}
Words with an erasure are not in $\Gamma^k$. The probability measure
\begin{equation}\label{eq:empirical}
 \nu_{\Pi,X}=\frac1{16^k}\sum_{w\in\Gamma^k}
       \delta_{(N_{\Pi,+}(w),N_{\Pi,-}(w))}
\end{equation}
describes the occupancies of a word drawn uniformly from all
non-erased words, including the unoccupied words.

\begin{theorem}[Marked critical law]\label{thm:poisson}
Assume \textup{(U)} or \textup{(G)}. Along any sequence on which
\begin{equation}\label{eq:critical}
 \rho_X=\frac{X}{16^k}\longrightarrow\rho\in(0,\infty),
 \qquad \alpha_X\longrightarrow\alpha\in[0,1],
\end{equation}
the empirical measure \eqref{eq:empirical} converges in probability
to the law of two independent random variables
\[
 Z_+\sim\Pois(\rho\alpha),\qquad
 Z_-\sim\Pois(\rho(1-\alpha)).
\]
The convergence holds in total variation on $\N_0^2$.
For a uniform origin, let $\Uniq_{\Pi,X}$ be the probability
that its word is unique, $\Id_{\Pi,X}$ the optimal probability
of identifying the origin, and $\Pred_{\Pi,X}$ the optimal
probability of predicting its label. Then
\begin{align}
 \Uniq_{\Pi,X}&\xrightarrow{\Prob}e^{-\rho},\label{eq:unique}\\
 \Id_{\Pi,X}&\xrightarrow{\Prob}\frac{1-e^{-\rho}}{\rho},
       \label{eq:identify}\\
 \Pred_{\Pi,X}&\xrightarrow{\Prob}
       \frac12+\frac1{2\rho}\E|Z_+-Z_-|.\label{eq:predict}
\end{align}
\end{theorem}

The choice of a uniform word in \eqref{eq:empirical} and that of a
uniform origin in \eqref{eq:unique}--\eqref{eq:predict} give different
laws. An origin visits a word in proportion to its occupancy.
This is why unique reconstruction and optimal identification have
different limits. At $\rho=1$ they are approximately $0.367879$
and $0.632121$, respectively. If the label is balanced,
the optimal prediction limit is approximately $0.836835$.
We derive these numbers in Section~\ref{sec:decisions}.
The integer-valued number of probes makes subsequences natural
in \eqref{eq:critical}.

\subsection{Relation to earlier work}

Prescribed quadratic-character signatures at several small primes have
long been studied. Lehmer, Lehmer and Shanks~\cite{LLS1970}
investigated integers with prescribed quadratic characters;
pseudosquares provide a particularly well-studied signature.
Pomerance and Shparlinski~\cite{PS2009} obtained distribution
results for pseudosquares and pseudopowers. Hanson, Vaughan and
Zhang~\cite{HVZ2017} studied least integers realizing prescribed
Legendre-symbol vectors and their relation to binary quadratic forms.
These works concern simultaneous observations at several primes, but
do not study the empirical marked occupancy of a fixed dyadic
catalogue under a randomly sampled panel.

A second relevant line obtains Poisson statistics by combining local
conditions through the Chinese remainder theorem. Kurlberg and
Rudnick~\cite{KR1999} treated spacings between quadratic residues;
Granville and Kurlberg~\cite{GK2008} developed general criteria for
Poisson spacing statistics; and Kurlberg~\cite{Kurlberg2009}
studied value sets of polynomials, including exceptional configurations
in local correlations. These are antecedents for both the Poisson
mechanism and the need to control failures of generic independence.
The statistic and scale here require an additional comparison. At
criticality, the panel modulus $Q_\Pi=\prod_{j=1}^k p_j$ satisfies
\[
 \frac{\log Q_\Pi}{\log X}\sim\frac{\log Y}{\log16}\longrightarrow\infty,
\]
so our fixed catalogue has length $Q_\Pi^{o(1)}$. Averaging over a
complete period modulo $Q_\Pi$ therefore does not describe this
catalogue directly.

Nor does a uniform local factorization hold for every nonzero shift.
For example, let $\Omega_p^+$ consist of residues at which all four
symbols equal $+1$. Character expansion and Weil's bound give
$|\Omega_p^+|/p=2^{-4}+O(p^{-1/2})$. The conditions for $n$ and
$n+1$ involve seven distinct affine factors, since
$L_2(n)=L_1(n+1)$. Hence
\[
 \frac1p\#\{n\bmod p:n,n+1\in\Omega_p^+\}
       =2^{-7}+O(p^{-1/2}),
\]
whereas the product of the two densities has main term $2^{-8}$.
Thus the uniform local-correlation hypothesis in
\cite[Theorem~1]{GK2008} cannot be invoked directly for these
four-form sets. Our collision argument treats the relevant
arithmetic exceptions with their increased collision weights.

The limiting occupancy calculation is classical; see
Barbour, Holst and Janson~\cite[Chapter~6, Section~6.2]{BHJ},
and Boucheron, Gamboa and L\'eonard~\cite[Proposition~2.3]{BGL2002}
for an empirical occupancy law. The language of random maps on
fixed inputs also connects the problem to universal hashing
\cite{CW}. Pairwise universality alone does not imply a critical
Poisson occupancy law: over $\F_q$, the maps $x\mapsto ax+b$
with independent uniform $a,b$ have independent uniform outputs at
any two distinct inputs, yet with probability $1-1/q$ they permute
the full catalogue $\F_q$. As $q\to\infty$, its empirical occupancy
law converges in probability to $\delta_1$, rather than $\Pois(1)$. Higher simultaneous
collisions are essential here. The subcritical independence from a
fixed label is also related to privacy amplification
\cite{BBCM1995} and the hashing lemma of
H\aa stad, Impagliazzo, Levin and Luby~\cite[Lemma~4.8]{HILL1999}.
Those general principles do not themselves establish the required
collision bounds for these Legendre panels.

The uniform square-class fibre bounds used below have direct
antecedents in de la Bret\`eche, Wang and Xu~\cite[Lemmas~3.2--3.3]{DBWX2026},
with the earlier inputs of Vaughan--Wooley and Evertse--Silverman
specified alongside Lemma~\ref{lem:fibres}. We retain a proof
adapted to the four forms. Pylaiev's recent preprint
\cite[Theorem~1.5]{Pylaiev2026} gives fixed-order estimates for
square products with squarefree polynomial values. Its squarefree-value
condition does not apply directly to our raw product
$D(n)=n(n+1)(3n+1)(3n+2)$, which is always divisible by $4$.

Other Poisson laws involving quadratic non-residues have a different
source of randomness. Basak, Nath and Zaharescu~\cite[Theorem~1]{BNZ}
study chains of small non-residues modulo a single large prime;
Basak, Berndt and Zaharescu~\cite{BBZ} study related distributions
and partitions. The random multiplicative models in
\cite{PoulyLong,PoulySharp} instead randomize signs at primes and
count rare patterns. Here the candidate integers and their labels
are fixed, and the panel is random. In particular, the marked limit
for \eqref{eq:liouville} preserves the actual label density and does
not establish $\alpha=1/2$ or a new cancellation estimate for $C$.
In the prime-factor observation experiment of Pouly~\cite{PoulyFactors},
the origin has harmonic weight and supplies the sampled prime factors.
Here the origin has uniform weight and the panel is drawn independently
of it. These different sampling laws lead to different decision limits.

The arithmetic contribution is the absolute averaged comparison
of simultaneous collisions in Proposition~\ref{prop:collision}.
It is at the critical weighted scale, covers every fixed partition
of origins into collision groups, and permits arbitrary prescribed
labels. The treatment of deficient square-class rank in
Proposition~\ref{prop:defect} and the averaged exponentiation in
Lemma~\ref{lem:average} supply the two main steps beyond the
generic one-prime estimate. Neither the alphabet count $16^k$ nor
the Poisson and decision formulas are claimed as new probabilistic
mechanisms. The analytic inputs are Heath-Brown's quadratic large
sieve~\cite[Corollary~2]{HB}, the GRH prime-character estimate in
Montgomery--Vaughan~\cite[Theorem~13.7]{MV}, and Weil's
finite-field character bound~\cite{Weil}.

Section~\ref{sec:collision} isolates the collision estimate;
Sections~\ref{sec:kernels}--\ref{sec:average} prove it.
Section~\ref{sec:moments} passes to the empirical marked law,
and Section~\ref{sec:decisions} derives the decisions and the
full additive threshold.

\section{The collision estimate behind the limit}\label{sec:collision}

It is convenient to work temporarily with binary observations even
at primes dividing a form. Replace each zero Legendre symbol by $+1$,
separately in the four columns, and write $\widetilde B_\Pi$ for
the resulting word in $\Gamma^k$. This is an auxiliary convention.
We first bound its effect and the effect of sampling with replacement.

\begin{lemma}[Two reductions]\label{lem:reductions}
For $k=O(\log X)$, uniformly in every distinct panel, the number of
origins at which $B_\Pi$ and $\widetilde B_\Pi$ differ is
\begin{equation}\label{eq:erasures}
 R_\Pi\ll k(X/Y+1)=o(X).
\end{equation}
An ordered independent sample of $k$ primes from $\mathcal P_Y$
has a repetition with probability $O(k^2/M)=o(1)$.
\end{lemma}

\begin{proof}
For $p>3$, each affine form has one zero modulo $p$. A union
bound over the four forms and the panel gives
$R_\Pi\ll\sum_{j\le k}(X/p_j+1)$.
Both prime ranges imply $k/Y=o(1)$ and $k/X=o(1)$.
The repetition bound is the union bound over pairs of sampled
positions; $M\asymp Y/\log Y$ and $(\log X)^2/M=o(1)$.
Conditional on having no repetition, an independent ordered
sample has exactly the required panel law.
\end{proof}

Until Section~\ref{sec:moments}, primes are sampled with
replacement and the auxiliary binary convention is used.
Fix $v\ge1$ and a partition $\mathcal G$ of $\{1,\ldots,v\}$
into $b\ge1$ nonempty groups. For an ordered tuple
$\boldsymbol n=(n_1,\ldots,n_v)$, let
$q_{\mathcal G}(\boldsymbol n)$ be the probability that a single
random prime makes the four-bit observations agree within each
group. No equality or inequality is imposed between different
groups. Independence of the sampled primes makes the
corresponding panel collision probability
$q_{\mathcal G}(\boldsymbol n)^k$.

If all four bits at all origins were independent and fair, this
single-prime probability would be
\begin{equation}\label{eq:qzero}
 q_0=16^{-(v-b)}.
\end{equation}
The following averaged comparison is the central estimate.
It is stronger than an unweighted assertion that most tuples
have no square-class relation.

\begin{proposition}[Averaged simultaneous collisions]\label{prop:collision}
Under \textup{(U)} or \textup{(G)}, for every fixed partition
$\mathcal G$ as above and every sequence
$k=\log_{16}X+O(1)$,
\begin{equation}\label{eq:collisionL1}
 \sum_{\substack{n_1,\ldots,n_v\in I_X\\
                  \text{pairwise distinct}}}
 \left|q_{\mathcal G}(\boldsymbol n)^k
                -16^{-k(v-b)}\right|=o(X^b).
\end{equation}
All constants and errors may depend on the fixed partition,
a fixed bound for $|k-\log_{16}X|$, and, in \textup{(G)}, on $A$.
In \textup{(U)} the error is understood along the chosen
admissible function $Y(X)$. No error depends on the labels.
\end{proposition}

For two origins in one group, this compares pair collisions
to $16^{-k}$. Higher occupancies require the same comparison
for more origins. Concentration of the empirical occupancy law
requires two groups. Keeping the absolute value in
\eqref{eq:collisionL1} permits arbitrary restrictions on the
labels afterwards.

The scale of the right side matters. There are about $X^v$
tuples, and at the critical scale a typical one has collision
probability of order $X^{-(v-b)}$. Their total contribution is
therefore of order $X^b$. An exceptional family of size
$o(X^v)$ is not automatically negligible at this scale:
its members may collide much more often. We control this
weighted exceptional contribution in Section~\ref{sec:relations}.

\section{Square classes on a dyadic interval}\label{sec:kernels}

For a positive integer $m$, write $\sfk(m)$ for the unique
squarefree positive integer such that $m/\sfk(m)$ is a square.
Equivalently, $\sfk(m)$ represents the class of $m$ in
$\mathbb Q_{>0}^{\times}/(\mathbb Q_{>0}^{\times})^2$.
We need both an injectivity fact and a bound for less restrictive
fibres.

\begin{lemma}[Separation of two kernels]\label{lem:separation}
Each of the maps
\[
 n\longmapsto\sfk(n(n+1)),\qquad
 n\longmapsto\sfk(D(n)),\qquad
 D(n)=\prod_{i=1}^4L_i(n),
\]
is injective on $I_X$.
\end{lemma}

\begin{proof}
Suppose $n(n+1)=da_n^2$. The class $d=1$ is impossible for
$n\ge1$, since $n^2<n(n+1)<(n+1)^2$. The number
\[
 \beta_n=2n+1+2a_n\sqrt d
\]
is a norm-one unit in $\mathbb Z[\sqrt d]$. If $m>n$ has the
same class, $\beta_m/\beta_n=u+v\sqrt d>1$ is another
integral norm-one unit. Its rational part $u$ is odd and
strictly greater than $1$, so
$\beta_m/\beta_n\ge3+2\sqrt2$.
On the other hand,
\[
 \frac{\beta_n}{n}
   =\left(1+\sqrt{1+\frac1n}\right)^2
\]
decreases with $n$. Thus $\beta_m/\beta_n<m/n<2$
for two origins in the same dyadic interval, a contradiction.

For the second map, put $x_n=9n(n+1)+1$. A direct identity gives
\begin{equation}\label{eq:quarticpell}
 x_n^2-9D(n)=1.
\end{equation}
If $D(n)=da_n^2$, use the units $x_n+3a_n\sqrt d$.
The case $d=1$ would give
$(x_n-3a_n)(x_n+3a_n)=1$, impossible for $n\ge1$.
For two origins $m>n$ with the same class, the rational part
of the quotient of their units is an integer
$u\equiv1\pmod9$, and $u>1$. Hence $u\ge10$.
The irrational part is positive, so multiplying back gives
$x_m>10x_n$. But $m<2n$ implies $x_m<4x_n$.
\end{proof}

The first assertion already implies that prescribing all four
individual square classes specifies at most one origin in $I_X$.
For the second map, Pouly~\cite[Lemma~3.1]{PoulyUnits} proves a
stronger separation: if $m>n$ and $\sfk(D(m))=\sfk(D(n))$, then
$m>6n$. Its proof uses the quotient of the associated units modulo $18$.
The quartic assertion also explains why the squarefree kernel of
the full product is itself a rich observable; it is not the same
observation as a fixed number of its quadratic signs.

\begin{lemma}[Uniform kernel fibres]\label{lem:fibres}
For every nonempty $S\subseteq\{1,2,3,4\}$, set
$F_S(n)=\prod_{i\in S}L_i(n)$. Uniformly over squarefree $d$,
\begin{equation}\label{eq:fibres}
 |\{n\in I_X:\sfk(F_S(n))=d\}|
 \begin{cases}
 \ll X^{1/2},&|S|=1,\\
 \le X^{o(1)},&|S|\ge2.
 \end{cases}
\end{equation}
In the second line, for every $\varepsilon>0$ there is a constant
depending on $\varepsilon$ and the fixed forms, but not on $d$,
which bounds the fibre by that constant times $X^\varepsilon$.
\end{lemma}

For $|S|\ge2$, these estimates are special cases of known uniform
bounds for square classes of polynomial values. In the notation of
de la Bret\`eche--Wang--Xu~\cite[Lemmas~3.2--3.3]{DBWX2026}, take
$P=F_S$, whose roots are distinct. For $|S|=2$, their Lemma~3.2
with $N=2X$ gives $O_{F_S,\varepsilon}(X^\varepsilon)$ uniformly
in $d$. For $|S|\ge3$, their Lemma~3.3 bounds the number of
integral points on $F_S(x)=dy^2$ by
$2^{O_{F_S}(1+\omega(d))}$. A nonempty fibre has $d\ll X^4$,
and then $\omega(d)\ll\log X/\log\log X$, so this is
$X^{o(1)}$, uniformly in $d$.
The quadratic estimate is obtained there from
Vaughan--Wooley~\cite[Lemma~3.5]{VaughanWooley1995}; the
higher-degree estimate follows from
Evertse--Silverman~\cite[Theorem~1(b)]{EvertseSilverman1986}.
We retain a proof adapted to the four affine forms, making explicit
the fixed norm equations and the uniformity in the prescribed classes.

\begin{proof}
The first bound follows by writing $L_i(n)=du^2$.
For the second, any prime greater than $3$ divides at most one
of the four values at a fixed origin: the determinants of two
of the affine forms are nonzero and have no prime factor
greater than $3$. A prescribed class $d$ therefore allows at
most
\[
 2^8\,4^{\omega(d)}=X^{o(1)}
\]
assignments of the individual classes $d_i=\sfk(L_i(n))$,
$i\in S$. The factor $2^8$ bounds the parity choices at $2$
and $3$. For a nonempty fibre, $d\ll X^4$, which makes this
estimate uniform.

Fix one such assignment and two distinct indices $i,j\in S$.
Write $L_i=a_in+b_i$, $L_j=a_jn+b_j$, and
$L_i=d_iu^2$, $L_j=d_jv^2$. Then
\begin{equation}\label{eq:norm}
 (a_iL_j+a_jL_i)^2-4a_ia_jd_id_j(uv)^2
       =(a_ib_j-a_jb_i)^2=:c_{ij}>0.
\end{equation}
Here $c_{ij}\in\{1,4,9\}$ is fixed. If $a_ia_jd_id_j$ is a square,
integer factorization of \eqref{eq:norm} gives $O(1)$
possibilities.
Otherwise consider the algebraic integer
\[
 z=a_iL_j+a_jL_i+2uv\sqrt{a_ia_jd_id_j}
\]
in the associated real quadratic field. It has norm $c_{ij}$,
so its principal ideal divides $(c_{ij})$. The number of such
ideal divisors is bounded independently of the field: each
of the finitely many rational primes dividing $c_{ij}$ has
at most two prime ideals above it, with bounded exponents.
For a fixed principal ideal its generators differ by units.
The two real embeddings relevant here lie between $c/X$ and
$CX$. Every real quadratic unit whose absolute value exceeds
$1$ has that absolute value at least $(1+\sqrt5)/2$: its trace
is an integer, and its norm is $+1$ or $-1$.
There are consequently $O(\log(2X))$ possible generators.
The rational part of $z$ is an affine function of $n$ with
nonzero slope, so each generator specifies at most one origin.
Multiplying by the number of class assignments proves the claim.
\end{proof}

\section{Prime-character estimates in the two ranges}\label{sec:prime}

Put $H=\log X$ and, for squarefree $d\ge1$, define
\begin{equation}\label{eq:bd}
 b_Y(d)=\frac1M\sum_{p\in\mathcal P_Y}\leg{d}{p}.
\end{equation}
The classes $1$ and $2$ must be retained separately:
$b_Y(1)=1$ and $b_Y(2)=-1$.
In (G), all other classes of polynomial size have small averages.
In (U), the large sieve leaves a set of exceptional classes of
subpolynomial cardinality.

\begin{lemma}[Uniform estimate under GRH]\label{lem:grh}
In range \textup{(G)}, for every fixed $C>0$, uniformly for
squarefree $d\le X^C$ with $d\notin\{1,2\}$,
\begin{equation}\label{eq:grh}
 |b_Y(d)|\ll_C \frac{H\log Y}{\sqrt Y}.
\end{equation}
In particular one may fix $s\in(0,1)$, depending on $A$, such
that the right side is $O_C(H^{-s})$.
\end{lemma}

\begin{proof}
The symbol $(d/p)$ is the value at $p$ of the real primitive
character with fundamental discriminant $d$ or $4d$.
Expand the condition $p\equiv3\pmod8$ in the four characters
modulo $8$. None of the resulting products is principal
unless $d=1$ or $2$. Their moduli are $O(X^C)$.
Under Dirichlet GRH, \cite[Theorem~13.7,
equation~(13.21)]{MV} gives, for a nonprincipal character
modulo $q$,
\[
 \sum_{p\le y}\chi(p)\ll\sqrt y\,\log(qy).
\]
The statement includes imprimitive characters.
Apply it at $Y$ and $Y/2$ to each product character and
divide by $M\asymp Y/\log Y$.
Since $\log Y=o(H)$, this proves \eqref{eq:grh}.
Any fixed $0<s<\min(1,A/2-1)$ is admissible after increasing $X$.
\end{proof}

\begin{lemma}[Few exceptional classes without GRH]\label{lem:exceptions}
In range \textup{(U)}, for every fixed $C>0$, the set
\begin{equation}\label{eq:exceptionalset}
 \mathcal E_C=
 \{d\le X^C:d\text{ squarefree},\ |b_Y(d)|>H^{-2}\}
       \cup\{1,2\}
\end{equation}
has cardinality $X^{o(1)}$.
\end{lemma}

\begin{proof}
We use the version of the quadratic large sieve that permits
non-squarefree coefficients. If $\mathcal S(Q)$ is the set
of real primitive characters of conductor at most $Q$, then
Heath-Brown \cite[Corollary~2, p.~238]{HB} proves
\begin{equation}\label{eq:HB}
 \sum_{\chi\in\mathcal S(Q)}
       \left|\sum_{m\le N}a_m\chi(m)\right|^2
 \ll_\varepsilon (QN)^\varepsilon(Q+N)
       \sum_{\substack{m_1,m_2\le N\\m_1m_2\text{ a square}}}
                       |a_{m_1}a_{m_2}|.
\end{equation}
The form of the last sum is essential because prime factors
will repeat.

Set $t=\lceil CH/\log Y\rceil$, and expand
$(\sum_{p\in\mathcal P_Y}\chi(p))^t$ as a Dirichlet polynomial
of length $N=\lfloor Y^t\rfloor$. Its coefficient at $m$
counts ordered $t$-tuples of primes with product $m$.
The square-product sum in \eqref{eq:HB} counts $2t$ prime
positions in which every prime occurs an even number of times.
Pairing equal occurrences bounds it by
$(2t-1)!!\,M^t\le(2t)^tM^t$.
Different positive squarefree $d$ induce different real
primitive characters of conductor at most $4X^C$.
Markov's inequality and \eqref{eq:HB} yield
\begin{equation}\label{eq:exceptionbound}
 |\mathcal E_C|
 \ll_{\varepsilon,C}
 (X^CY^t)^\varepsilon(X^C+Y^t)
       \left(\frac{2tH^4}{M}\right)^t+2.
\end{equation}
Now $X^C\le Y^t\le X^CY$ and $M\asymp Y/\log Y$.
The factor $Y^t$ in $X^C+Y^t$ is cancelled by the
corresponding factor in $M^t$. The remaining logarithm,
apart from the $\varepsilon$-factor, is at most
\[
 O_C\bigl(t\log(2tH^4\log Y)\bigr)=o(H).
\]
Indeed, $\log H=o(\log Y)$ and $\log Y=o(H)$.
Thus \eqref{eq:exceptionbound} is at most
$X^{2C\varepsilon+o(1)}+2$.
Taking $\varepsilon>0$ arbitrarily small proves the result;
no estimate with an $X$-dependent $\varepsilon$ is used.
\end{proof}

For a fixed number $v$ of origins we take $C>4v$.
In (G) set $\mathcal E=\{1,2\}$ and use the exponent $s$
of Lemma~\ref{lem:grh}; in (U) set $\mathcal E=\mathcal E_C$
and $s=2$. In both cases
\begin{equation}\label{eq:unifiedprime}
 |\mathcal E|=X^{o(1)},\qquad
 |b_Y(d)|\ll_v H^{-s}\quad(d\notin\mathcal E,\ d\ll_v X^{4v}).
\end{equation}
The estimate $H^{-s}$ tends to zero, but under (G) it need
not be $o(H^{-1})$. Section~\ref{sec:average} addresses
exactly this loss when a collision probability is raised
to $k\asymp H$.

\section{Controlling tuples with square-class relations}\label{sec:relations}

Fix the partition $\mathcal G$ from
Proposition~\ref{prop:collision} and put $h=v-b$.
For each group and each of the four forms, equality of its
bits is imposed by comparing all its origins to one chosen
origin. The products of these $4h$ comparisons form a vector
space $V$ over $\F_2$ of dimension $4h$.
More explicitly, a vector $\xi\in V$ selects some of the
$4v$ form values so that, in each group, each form index
is selected an even number of times.
Its evaluated square class is
\[
 d_{\boldsymbol n}(\xi)=
 \sfk\!\left(\prod_{(j,i)\text{ selected by }\xi}L_i(n_j)\right).
\]
All such classes are $\ll_v X^{4v}$.

Away from primes dividing any form value, Fourier expansion
of the equality indicators on the sign cube gives
\begin{equation}\label{eq:fourier}
 q_{\mathcal G}(\boldsymbol n)
 =2^{-4h}\sum_{\xi\in V}b_Y(d_{\boldsymbol n}(\xi))
                +O_v(H/Y).
\end{equation}
There are $O_v(H/\log Y)$ excluded primes in $\mathcal P_Y$,
since their product divides a fixed product of polynomial
size in $X$. Dividing by $M\asymp Y/\log Y$ justifies the
error, including the auxiliary treatment of zero symbols.

Let $U=U(\boldsymbol n)\subseteq V$ be the subspace spanned
by the nonzero vectors $\xi$ with
$d_{\boldsymbol n}(\xi)\in\mathcal E$. Put
\[
 r=4h-\dim U.
\]
For vectors outside $U$, \eqref{eq:unifiedprime} applies.
For vectors in $U$, use $|b_Y|\le1$.
Consequently, at $k=\log_{16}X+O(1)$,
\begin{equation}\label{eq:rankbound}
 q_{\mathcal G}(\boldsymbol n)\le
       2^{-r}+O_v(H^{-s}+H/Y),\qquad
 q_{\mathcal G}(\boldsymbol n)^k\le X^{-r/4+o(1)}.
\end{equation}
The second estimate is uniform over tuples for fixed $v$.
Its subpolynomial factor is permitted in the exceptional
count below. It would be insufficient by itself for the
main contribution.

\begin{proposition}[Negligible weighted exceptional tuples]\label{prop:defect}
For fixed $v,\mathcal G$ and $k=\log_{16}X+O(1)$,
\begin{equation}\label{eq:defect}
 \sum_{\substack{\boldsymbol n\in I_X^v\text{ pairwise distinct}\\
                    U(\boldsymbol n)\ne0}}
       q_{\mathcal G}(\boldsymbol n)^k=o(X^b).
\end{equation}
The number of tuples in this sum is also $o(X^v)$.
\end{proposition}

\begin{proof}
There are only finitely many possible formal subspaces $U$
and bases, with a bound depending on $v$. Choose a basis of
$U$ from its exceptional generators and prescribe the class
in $\mathcal E$ of every basis vector. There are
$|\mathcal E|^{O_v(1)}=X^{o(1)}$ such assignments.
Fix one assignment for now. Multiplication in the group of
square classes then specifies the evaluated class of every
vector in $U$. These prescribed classes have size $X^{O_v(1)}$.

Let $\mathcal S$ be the exact stratum with this $U$ and these
prescribed basis classes. We estimate its size by counting tuples
satisfying the prescribed relations. This larger constrained set
may include tuples with additional relations; the probability bound
\eqref{eq:rankbound} is used only on $\mathcal S$.

\paragraph{Successive choices of origins.}
Choose one initial origin in each group. Order the remaining
origins after the initial origin of their own group.
Let $V_j$ be the comparison space supported on the origins
exposed so far, and let $U_j=U\cap V_j$.
An initial origin contributes no comparisons.
A noninitial origin increases $\dim V_j$ by four, and
increases $\dim U_j$ by a number $c_j\in\{0,1,2,3,4\}$.
Projection to its four new coordinates identifies
$U_j/U_{j-1}$ with a $c_j$-dimensional subspace of $\F_2^4$.
The newly imposed relations therefore prescribe $c_j$
independent products of the four new forms after the
previous origins have been fixed.

Set $a_j=4-c_j$. Summing over noninitial origins gives
$\sum_j a_j=r$.
An initial origin has at most $X$ choices. For a noninitial
one the number of choices is at most $X^{e(a_j)+o(1)}$, where
\begin{equation}\label{eq:ranktable}
 \begin{array}{c|ccccc}
 a&0&1&2&3&4\\ \hline
 e(a)&0&0&0&1/2&1 .
 \end{array}
\end{equation}
One relation invokes Lemma~\ref{lem:fibres}. Any two
independent vectors in $\F_2^4$ have a nonzero combination
involving at least two coordinates, which gives the
$X^{o(1)}$ bound when $c_j\ge2$. When $c_j=4$, all four
individual classes are prescribed and Lemma~\ref{lem:separation}
gives at most one origin.
The useful comparison is
\begin{equation}\label{eq:exponents}
 e(a)-a/4\le0,\qquad
 e(a)-a/4\le-1/4\quad\hbox{for }a=1,2,3.
\end{equation}
Combining the successive choices with \eqref{eq:rankbound} gives
the following exponent for the total weighted contribution of the
fixed stratum:
\begin{equation}\label{eq:stratumweight}
 \begin{aligned}
 \sum_{\boldsymbol n\in\mathcal S}
       q_{\mathcal G}(\boldsymbol n)^k
 &\le X^{\,b+\sum_j e(a_j)-r/4+o(1)}\\
 &=X^{\,b+\sum_j(e(a_j)-a_j/4)+o(1)}.
 \end{aligned}
\end{equation}
Here $j$ runs over the noninitial origins. The factor $X^b$
comes from the initial origin in each group, and
$\sum_j a_j=r$ accounts for the full collision-probability cost.
Thus any increment with $a_j\in\{1,2,3\}$ makes the contribution
at most $X^{b-1/4+o(1)}$. It remains to save a power when all
increments are zero or four.

We may change the initial origins and their exposure order in the
remaining cases. The parity definition of $V$, the exact subspace
$U$, and the prescribed evaluation of its basis do not depend on
these choices. Only the filtration $U_j=U\cap V_j$ and its individual
increments change. Their sum still gives
$\sum_j a_j=4(v-b)-\dim U=r$, so both \eqref{eq:rankbound} and
\eqref{eq:stratumweight} remain valid. Below, an exposure order is
chosen from the indices of a specified irregularity. There are only
finitely many such choices for fixed $v$, and a finite union of
the resulting bounds suffices.

\paragraph{Every exceptional tuple has an arithmetic irregularity.}
Fix $\eta=1/(100(v+1))$.
Write $L_i(n)=d_i(n)s_i(n)^2$ with $d_i(n)$ squarefree;
the \emph{square part} in the following argument is the root
$s_i(n)$, not $s_i(n)^2$.
Call a tuple irregular if at least one of the following holds:
\begin{enumerate}
\item Some $s_i(n_j)>X^\eta$.
\item Some $L_i(n_j)$ has gcd greater than $X^\eta$
with one of the prescribed exceptional basis classes.
\item Two form values at distinct origins have gcd greater
than $X^\eta$.
\end{enumerate}
Every tuple in the fixed nonzero stratum is irregular.
To see this, suppose otherwise and choose a nonzero basis
relation. Each selected individual class has size
$\gg X^{1-2\eta}$. Its gcd with each other selected class
is at most $X^\eta$, or is bounded by a fixed constant
when the forms are at the same origin. Removing all common
prime divisors from one selected class leaves a factor
of size at least
\begin{equation}\label{eq:privatefactor}
 c_vX^{1-2\eta-(4v-1)\eta}.
\end{equation}
That factor occurs in exactly one selected squarefree
class, so it divides the evaluated class of the basis
relation. It also divides the original form value.
Since $1-(4v+2)\eta>0$, this contradicts the absence
of the second irregularity.

\paragraph{Large square parts and prescribed divisors.}
For the first irregularity, make the affected origin
initial in its group. Its possible values are bounded by
\begin{equation}\label{eq:largesquare}
 \sum_{X^\eta<s\ll\sqrt X}O(X/s^2+1)
       \ll X^{1-\eta}+X^{1/2}.
\end{equation}
For the second, again make the affected origin initial
and sum over divisors $g>X^\eta$ of the relevant fixed
class. That class has $X^{o(1)}$ divisors, and each
divisibility condition allows $O(X/g+1)$ origins.
There are at most $X^{1-\eta+o(1)}$ possibilities.
In both cases the remaining successive choices,
combined with \eqref{eq:exponents} and \eqref{eq:rankbound},
contribute at most $X^{b-\eta+o(1)}$.

\paragraph{A large gcd between two origins.}
Discard the first irregularity, so all square parts
are at most $X^\eta$.
For two unrestricted origins the number of pairs with
a specified pair of forms having gcd greater than $X^\eta$
is at most
\begin{equation}\label{eq:largegcd}
 \sum_{X^\eta<g\ll X}O((X/g+1)^2)
       \ll X^{2-\eta}+X\log X .
\end{equation}
If the origins are in different groups, choose them both
as initial origins and use this saving.
If they are in the same group, expose the pair first,
as its initial origin and first addition, before any
other noninitial origin.
If that addition has $a=4$, \eqref{eq:largegcd}
replaces $X^2$ possibilities for the pair.
If $1\le a\le3$, the strict inequality in
\eqref{eq:exponents} suffices.

It remains to treat the zero-rank addition $a=0$.
The whole four-dimensional comparison space of this
first pair lies in $U$. Hence the four classes
\[
 h_i=\sfk(L_i(m)L_i(n))
\]
are fixed by the prescribed basis classes.
Write $L_i(n)=d_is_i^2$, $L_i(m)=d_i't_i^2$ and
$g_i=\gcd(d_i,h_i)$. Then
\begin{equation}\label{eq:ratios}
 d_i'=\frac{d_ih_i}{g_i^2},\qquad
 \frac{L_i(m)}{L_i(n)}
       =\frac{h_it_i^2}{g_i^2s_i^2}.
\end{equation}
Each $g_i$ is a divisor of the fixed integer $h_i$,
so it has $X^{o(1)}$ possibilities. For $i=1,2$,
the inequalities $s_i,t_i\le X^\eta$ imply that the
pair of ratios in \eqref{eq:ratios} has at most
$X^{4\eta+o(1)}$ possible values.
The two ratios
\[
 R_1=m/n,\qquad R_2=(m+1)/(n+1)
\]
are distinct because $m\ne n$, and they specify the
ordered pair uniquely:
\[
 n=\frac{R_2-1}{R_1-R_2},\qquad m=R_1n.
\]
Thus $X^{4\eta+o(1)}$ replaces the generic factor $X$
for an initial origin and its zero-rank addition.
This is a power saving.

The intermediate increments save at least $1/4$ in the exponent
of \eqref{eq:stratumweight}. Each of the first two irregularities
saves $\eta$ in an initial-origin count. A large gcd between two
free origins gives the same saving by \eqref{eq:largegcd}; for a
zero-rank addition, the saving is $1-4\eta$. Since
$\eta<1/4$ and $1-4\eta>\eta$, every case is bounded by
$X^{b-\eta+o(1)}$ for a fixed assignment.
Summing over the finitely many indices and formal bases, and the
$X^{o(1)}$ assignments of basis classes, still gives
\[
 \sum_{\substack{\boldsymbol n\in I_X^v\text{ pairwise distinct}\\
                    U(\boldsymbol n)\ne0}}
       q_{\mathcal G}(\boldsymbol n)^k
       \le X^{b-\eta+o(1)}=o(X^b),
\]
which proves \eqref{eq:defect}.
For the unweighted assertion, the same union of
irregularities, estimated by \eqref{eq:largesquare},
the divisor bound, and \eqref{eq:largegcd}, has
$X^{v-\eta+o(1)}=o(X^v)$ tuples.
\end{proof}

The last case is the reason that generic square-class
rank alone does not finish the argument. A rank-zero
addition pays no probability factor. Two affine ratios,
together with small square parts, instead limit how
many such pairs can occur.

\section{Raising a one-prime estimate to many probes}\label{sec:average}

For tuples with $U=0$, \eqref{eq:fourier} gives
$q=q_0+O_v(H^{-s}+H/Y)$.
In (U), $s=2$ and $k=O(H)$, so
\begin{equation}\label{eq:unconditionalpower}
 q^k=q_0^k(1+o(1))
\end{equation}
uniformly on these tuples.
In (G), $s$ can be smaller than $1$; multiplying the
pointwise error by $k$ need not give a vanishing quantity.
We now prove the mean estimate that replaces this
unsuccessful uniform exponentiation.

\begin{lemma}[Averaged exponentiation under GRH]\label{lem:average}
In range \textup{(G)}, for every fixed partition and
$k=\log_{16}X+O(1)$,
\begin{equation}\label{eq:averagepower}
 \frac1{X^v}\sum_{\substack{\boldsymbol n\in I_X^v\\U(\boldsymbol n)=0}}
       \left|\frac{q_{\mathcal G}(\boldsymbol n)^k}{q_0^k}-1\right|
       =o(1).
\end{equation}
Repeated origins are allowed in this sum.
\end{lemma}

\begin{proof}
If $h=0$, there are no comparisons and $q=q_0=1$.
Assume $h>0$. For a fixed prime $p$, let
$I_p(\boldsymbol n)$ be the indicator of all within-group
comparisons, with the auxiliary convention at zero.
Let $m_p$ be its mean when the $v$ origins are uniform
and independent modulo $p$.

For one uniform residue $n\bmod p$, every four-bit
pattern has probability
\begin{equation}\label{eq:weilpattern}
 \frac1{16}+O(p^{-1/2}).
\end{equation}
Indeed, expand its indicator into the sixteen products
of the four characters. Every nonempty product is the
character of a polynomial with distinct simple roots
modulo $p>3$ and degree at most four. Weil's character-sum
bound \cite[p.~206]{Weil} gives $O(\sqrt p)$ for its
complete sum. Changing the values at the four zero
residues adds $O(1/p)$ to the probability.
Independence of the $v$ uniform residues therefore gives
\begin{equation}\label{eq:mp}
 m_p=q_0+O_v(p^{-1/2}),\qquad
 \overline m:=M^{-1}\sum_{p\in\mathcal P_Y}m_p
       =q_0+O_v(Y^{-1/2}).
\end{equation}

For independent uniform origins in the actual dyadic
interval, put
\[
 \Delta=M^{-1}\sum_{p\in\mathcal P_Y}(I_p-m_p).
\]
Then $q=\overline m+\Delta$.
In a comparison model, let the $v$ residues at every
prime be uniform and independent, also independently
across the primes. In that model the summands defining
$\Delta$ are independent, centered and bounded.
Hoeffding's inequality \cite[Theorem~2]{Hoeffding},
integrated against the moment weight, gives
$\E|\Delta|^\ell\le(C\ell/M)^{\ell/2}$.

Write $\E_X$ for expectation over $v$ independent uniform origins
in $I_X$, and $\E_{\mathrm{CRT}}$ for expectation in the comparison
model. For an ordered list $\boldsymbol p=(p_1,\ldots,p_{2j})$
of primes, with repetitions allowed, put
\[
 G_{\boldsymbol p}=
       \prod_{\ell=1}^{2j}(I_{p_\ell}-m_{p_\ell}),\qquad
 Q_{\boldsymbol p}=\prod_{p\in\{p_1,\ldots,p_{2j}\}}p.
\]
The product defining $Q_{\boldsymbol p}$ uses each distinct prime
once. The function $G_{\boldsymbol p}$ has absolute value at most
one and depends only on the $v$ residues modulo $Q_{\boldsymbol p}$.
For a single uniform origin in an interval of $X$ consecutive integers,
the total variation distance of its residue law modulo $Q$ from
uniformity is at most $Q/(2X)$. Tensorizing over the $v$ origins
and using the Chinese remainder theorem therefore gives
\[
 \left|\E_XG_{\boldsymbol p}
             -\E_{\mathrm{CRT}}G_{\boldsymbol p}\right|
       \le \frac{vQ_{\boldsymbol p}}{X}
       \le \frac{vY^{2j}}{X}.
\]
Consequently, for every integer $j\ge1$,
\begin{align}
 \E_X\Delta^{2j}
 &=M^{-2j}
     \sum_{\boldsymbol p\in\mathcal P_Y^{2j}}
           \E_XG_{\boldsymbol p}\notag\\
 &=\E_{\mathrm{CRT}}\Delta^{2j}
       +O_v(Y^{2j}/X).
       \label{eq:crtcomparison}
\end{align}
The implicit constant is independent of $j$: there are $M^{2j}$
terms, each with coefficient $M^{-2j}$. Combining
\eqref{eq:crtcomparison} with the comparison-model moment bound
and Cauchy--Schwarz yields
\begin{equation}\label{eq:deltamoments}
 \E_X|\Delta|^j\le
       (C_vj/M)^{j/2}+O_v(Y^j/\sqrt X),
\end{equation}
again with constants independent of $j$. These are unconditional
moments over the origins; restricting their nonnegative integrands
to $U=0$ can only decrease them.

Choose the exponent $s\in(0,1)$ from Lemma~\ref{lem:grh}.
On $U=0$, equations~\eqref{eq:fourier} and \eqref{eq:mp} give
$|\Delta|\ll_v H^{-s}$. Thus, for a fixed constant $C_v'>0$,
\[
 T:=k|\Delta|/q_0\le C_v'H^{1-s}.
\]
Choose $K_v\ge8e\max(1,C_v')$ and put
$J=\lceil K_vH^{1-s}\rceil$.
Using $(J+1)!\ge((J+1)/e)^{J+1}$, we obtain uniformly on $U=0$
\begin{align*}
 0\le e^T-\sum_{j=0}^{J}\frac{T^j}{j!}
 &\le e^T\frac{T^{J+1}}{(J+1)!}\\
 &\le \exp(C_v'H^{1-s})
            \left(\frac{eC_v'}{K_v}\right)^{J+1}\\
 &\le \exp\!\left(-(K_v\log8-C_v')H^{1-s}\right)
       =o(1).
\end{align*}
The coefficient $K_v\log8-C_v'$ is positive. At the same time,
because $s>0$ is fixed and $\log Y=A\log H$,
\[
 J\log Y=o(H),\qquad J\log H=o(H).
\]
We may therefore average the truncated series on
$U=0$ and bound its terms by the unconditional moments
\eqref{eq:deltamoments}. The nonconstant terms from
the first part of that bound sum to at most
\begin{equation}\label{eq:seriesbound}
 \sum_{j=1}^{J}
       \left(\frac{C_vk}{\sqrt{jM}}\right)^j=o(1),
\end{equation}
because $k/\sqrt M\to0$ for $A>2$.
The completion errors sum to
\[
 X^{-1/2}\exp\bigl(O_v(J\log(kY+2))\bigr)
       =X^{-1/2+o(1)}.
\]
It follows that
$\E[\ind_{U=0}(e^{k|\Delta|/q_0}-1)]=o(1)$.

Finally $k|\overline m-q_0|=O_v(H/\sqrt Y)=o(1)$.
For $z\ge-1$ and integer $k\ge1$,
$|(1+z)^k-1|\le e^{k|z|}-1$.
Apply this with $z=(q-q_0)/q_0$ and use the preceding
exponential estimate. This proves \eqref{eq:averagepower}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:collision}]
On $U=0$, use \eqref{eq:unconditionalpower} in (U)
or Lemma~\ref{lem:average} in (G). Since
$X^vq_0^k\asymp X^b$, the contribution to
\eqref{eq:collisionL1} is $o(X^b)$.
For $U\ne0$, the sum of $q^k$ is $o(X^b)$ by
Proposition~\ref{prop:defect}. The sum of the comparison
term $q_0^k$ over the same tuples is also $o(X^b)$,
because there are $o(X^v)$ such tuples.
\end{proof}

\section{From collisions to a marked Poisson law}\label{sec:moments}

We first prove the empirical limit for the auxiliary binary
words and independent sampled primes. Write $B=16^k$ for
the number of words in this section; the letter $M$ still
denotes the number of available primes. Put
$X_+=X\alpha_X$ and $X_-=X-X_+$.
For nonnegative integers $s,t$, define the empirical
factorial moment
\[
 F_{s,t}(\Pi)=\frac1B\sum_{w\in\Gamma^k}
       \fall{N_{\Pi,+}(w)}s\fall{N_{\Pi,-}(w)}t ,
\]
where $\fall uj=u(u-1)\cdots(u-j+1)$ for $j\ge1$
and $\fall u0=1$. In this section the counts initially
refer to $\widetilde B_\Pi$.

\begin{lemma}[Empirical factorial moments]\label{lem:moments}
Under \eqref{eq:critical}, for every fixed $s,t\ge0$,
\begin{equation}\label{eq:factoriallimit}
 F_{s,t}(\Pi)\longrightarrow
       (\rho\alpha)^s\bigl(\rho(1-\alpha)\bigr)^t
       \quad\hbox{in }L^2
\end{equation}
for independent sampled primes and the auxiliary binary
convention.
\end{lemma}

\begin{proof}
The cases of total degree at most one are deterministic:
\[
 F_{0,0}=1,\qquad
 F_{1,0}=X_+/B,\qquad
 F_{0,1}=X_-/B.
\]
They have the claimed $L^2$ limits, including when $\alpha=0$ or
$\alpha=1$. We may therefore assume $v=s+t\ge2$.
For a uniform word chosen independently of the panel,
the product of falling factorials counts ordered tuples
of distinct origins, $s$ positive and $t$ negative,
all producing that word. Conditional on their words
coinciding, a uniform word equals the common word
with probability $B^{-1}$.
Proposition~\ref{prop:collision}, for one group,
therefore gives
\begin{align}
 \E F_{s,t}
 &=B^{-1}
   \sum_{\substack{n_1,\ldots,n_v\text{ distinct}\\
                    \text{prescribed labels}}}
        q_{\{1,\ldots,v\}}(\boldsymbol n)^k \notag\\
 &=B^{-v}\fall{X_+}s\fall{X_-}t+o(1)
       \longrightarrow
       (\rho\alpha)^s\bigl(\rho(1-\alpha)\bigr)^t .
       \label{eq:firstmoment}
\end{align}
The error remains valid for arbitrary prescribed labels
because the unlabelled error was summed in absolute value.

For the second moment of $F_{s,t}$, choose two uniform
words independently. The two ordered lists of origins
form two collision groups, with coefficient $B^{-2}$.
If the lists are disjoint, Proposition~\ref{prop:collision}
for two groups gives the square of the limit in
\eqref{eq:firstmoment}, with error $o(1)$.
More explicitly, the main count is
$B^{-2v}\fall{X_+}{2s}\fall{X_-}{2t}$.
If the lists overlap, their common origin forces the
two words to agree. The remaining distinct origins
then belong to one connected collision group.
For each of the finitely many overlap patterns,
Proposition~\ref{prop:collision} bounds the sum of
collision probabilities by $O_v(X)$.
The contribution is thus
$O_v(X/B^2)=o(1)$.
This proves \eqref{eq:factoriallimit}.
\end{proof}

\begin{proof}[Proof of the empirical-law part of Theorem~\ref{thm:poisson}]
From any sequence of $X$ we may select a subsequence
along which all the convergences in
Lemma~\ref{lem:moments} hold almost surely, by a
diagonal extraction over the countably many fixed
pairs $(s,t)$.
For each resulting realization, the first moments
give tightness of the empirical measures on $\N_0^2$.
Higher moments give the uniform integrability needed
to identify all factorial moments of any weak limit.
Those moments are the moments of the indicated pair
of independent Poisson variables. This law is
moment-determinate, since its exponential moments
are finite in a neighbourhood of zero.
Every subsequential limit is consequently the same
Poisson product law.

On the discrete space $\N_0^2$, weak convergence
to a probability measure implies total variation
convergence: first restrict to a finite box having
arbitrarily large limiting mass, and then sum the
pointwise differences within that box.
The subsequence argument proves total variation
convergence in probability for the original sequence.
The same reasoning, using the second moments,
permits integration of functions bounded in absolute
value by a constant times $1+x+y$.

Lemma~\ref{lem:reductions} now transfers convergence
in probability to the distinct-prime panel.
This conditioning step is not an assertion about
the expectations of arbitrary unbounded statistics.
Finally remove all origins having an actual erasure
from their auxiliary binary bins. There are
$R_\Pi=o(X)$ such origins, uniformly in the panel.
At most $R_\Pi$ bins change, so the total variation
distance between the two empirical occupancy measures
is at most
\[
 R_\Pi/B=o(1)
\]
at critical load. This proves the claimed limit for
the actual non-erased words.
\end{proof}

\section{Identification, prediction and the full threshold}\label{sec:decisions}

\subsection{The three decision quantities}

For any fixed panel and its full observation alphabet,
let $N(w)=N_+(w)+N_-(w)$ include the bins with erasures.
The uniform prior on origins gives the exact identities
\begin{align}
 \Uniq_{\Pi,X}
   &=\frac1X\sum_w\ind_{\{N(w)=1\}},\label{eq:finiteuniq}\\
 \Id_{\Pi,X}
   &=\frac1X\sum_w\ind_{\{N(w)>0\}},\label{eq:finiteid}\\
 \Pred_{\Pi,X}
   &=\frac1X\sum_w\max(N_+(w),N_-(w)).
       \label{eq:finitepred}
\end{align}
For identification, a decoder can choose one origin
from each nonempty bin, and can correctly identify
no more than one origin in that bin. Randomizing the
choice cannot improve its average success.
For label prediction, choosing a majority label
in every bin attains \eqref{eq:finitepred}.

In the auxiliary model the sums are over $B$ words,
so each right side is $B/X$ times an empirical mean.
The law of $Z=Z_++Z_-$ is $\Pois(\rho)$.
Applying Section~\ref{sec:moments} to the first two
bounded functions gives
\[
 \rho^{-1}\Prob(Z=1)=e^{-\rho},\qquad
 \rho^{-1}\Prob(Z>0)=\frac{1-e^{-\rho}}{\rho}.
\]
The function $\max(x,y)$ has linear growth.
Its empirical mean converges by uniform integrability;
for example the contribution on $x+y>K$ is at most
the empirical second moment of $x+y$ divided by $K$.
Since
$\max(x,y)=(x+y+|x-y|)/2$, this gives
\eqref{eq:predict}.

Changing the word assigned to one origin changes the
number of singleton bins by at most two. It changes
each optimal success probability in
\eqref{eq:finiteid}--\eqref{eq:finitepred} by at most
$1/X$: for any fixed decoder only that origin's
success indicator can change, and one then optimizes.
Thus the $R_\Pi=o(X)$ erasures change all three
limits by $o(1)$. This completes the proof of
Theorem~\ref{thm:poisson}.

\subsection{A balanced label at critical load}

If $\alpha=1/2$, the two Poisson means are $\rho/2$.
For $j\ge0$ define the modified Bessel functions by
the convergent series
\[
 I_j(\rho)=\sum_{\ell\ge0}
       \frac{(\rho/2)^{2\ell+j}}{\ell!(\ell+j)!}.
\]
Directly from the two Poisson mass functions,
$\Prob(Z_+-Z_-=j)=e^{-\rho}I_j(\rho)$.
The difference $Z_+-Z_-$ has the Skellam distribution
\cite{Skellam1946}; the equal-mean case was studied earlier
by Irwin~\cite{Irwin1937}. We derive the required absolute
moment directly. Writing $D=Z_+-Z_-$, the Poisson shift identity gives
\[
 \E[D\ind_{\{D\ge1\}}]
   =\frac{\rho}{2}
       \bigl(\Prob(D\ge0)-\Prob(D\ge2)\bigr).
\]
By symmetry,
$\E|D|=\rho(\Prob(D=0)+\Prob(D=1))$.
Consequently the balanced prediction limit is
\begin{equation}\label{eq:bessel}
 \frac12+\frac{e^{-\rho}}2\bigl(I_0(\rho)+I_1(\rho)\bigr).
\end{equation}
At load one the three limits are
\[
 \begin{array}{ll}
 \text{unique origins:}&0.3678794412\ldots,\\
 \text{optimal identification:}&0.6321205588\ldots,\\
 \text{optimal balanced-label prediction:}&0.8368350115\ldots .
 \end{array}
\]
The last value is a consequence of balanced marks,
not an assertion that the Liouville labels have
limiting density $1/2$.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.94\textwidth]{decision_limits.pdf}
 \caption{The three critical limits as functions of the
 load $\rho=X/16^k$. Label prediction is shown for
 $\alpha=1/2$. These are the formulas of
 Theorem~\ref{thm:poisson}, not fitted curves or
 estimates from simulated Liouville data.}
 \label{fig:limits}
\end{figure}

\subsection{Leaving the critical window}

We finish by proving the full additive threshold.
Couple all distinct-prime panels as prefixes of a
uniform permutation of $\mathcal P_Y$.
Appending a row refines the partition into observed
words. The fraction of nonunique origins decreases
under refinement.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}, upper side]
Fix $D>0$ and consider the prefix of length
$\lceil k_\ast(X)+D\rceil$.
Its load lies in the compact interval
$[16^{-D-1},16^{-D}]$.
Along every subsequence one may extract a convergent
load subsequence. Applying Theorem~\ref{thm:poisson}
with constant labels, since uniqueness is independent
of the labels, bounds the limiting fraction of nonunique
origins by $1-\exp(-16^{-D})$.
For any $k-k_\ast(X)\to+\infty$, this prefix is
eventually contained in the $k$-row panel.
Monotonicity gives the same bound for that panel.
Letting $D\to\infty$ proves that the fraction of
nonunique origins tends to zero in probability.
All origins with unique words can be identified
and labelled correctly.
\end{proof}

For the lower side, write $\mathcal D_{\Pi,X}$ for
the distance in \eqref{eq:independence}. For each
fixed panel a direct calculation of the two binary
label probabilities gives
\begin{equation}\label{eq:tvformula}
 \mathcal D_{\Pi,X}
 =\frac1X\sum_w
       |(1-\alpha_X)N_+(w)-\alpha_XN_-(w)|.
\end{equation}
This distance is nondecreasing when a row is appended:
the shorter observation is a deterministic function
of the longer one, and total variation contracts
under that map.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}, lower side]
For identification, a counting bound already settles the subcritical
range. Every fixed panel has at most $16^k$ non-erased words, and
at most $R_\Pi$ occupied words with an erasure, since each of the
latter contains at least one erased origin. Equations
\eqref{eq:finiteuniq}--\eqref{eq:finiteid} give, for every panel,
\begin{equation}\label{eq:subcritical-identification}
 0\le\Uniq_{\Pi,X}\le\Id_{\Pi,X}
       =\frac{|B_\Pi(I_X)|}{X}
       \le\frac{16^k+R_\Pi}{X}.
\end{equation}
If $k-k_\ast(X)\to-\infty$, then $k=O(\log X)$, and
Lemma~\ref{lem:reductions} yields
\[
 \sup_\Pi\Id_{\Pi,X}
       \le16^{\,k-k_\ast(X)}
             +O\!\left(\frac{k}{Y}+\frac{k}{X}\right)
       \longrightarrow0.
\]
This proves the subcritical identification and uniqueness statements
uniformly over the panels.
The label-independence assertion requires the critical law.

At a fixed critical load, with $\alpha_X\to\alpha$,
the empirical law and its first-moment integrability
give
\[
 \mathcal D_{\Pi,X}\xrightarrow{\Prob}
 \frac1\rho\E|(1-\alpha)Z_+-\alpha Z_-|.
\]
The random variable inside the absolute value has
mean zero and variance $\rho\alpha(1-\alpha)$.
Cauchy--Schwarz bounds this limit by
\begin{equation}\label{eq:tvbound}
 \sqrt{\frac{\alpha(1-\alpha)}{\rho}}
       \le\frac1{2\sqrt\rho}.
\end{equation}
The actual erasures change \eqref{eq:tvformula}
by $o(1)$, either directly or by coupling the joint
laws and their word marginals.

Fix $D>0$ and use the prefix of length
$\lfloor k_\ast(X)-D\rfloor$, which is nonnegative
for large $X$. Its load is in
$[16^D,16^{D+1}]$.
From any subsequence one may extract convergent
loads and convergent label proportions.
The bound \eqref{eq:tvbound} then gives an upper
limit $16^{-D/2}/2$ in probability.
If $k-k_\ast(X)\to-\infty$, the $k$-row observation
is eventually a shorter prefix. Contraction of
total variation gives the same bound for it.
Let $D\to\infty$ to prove \eqref{eq:independence}.

Under the product law in \eqref{eq:independence},
no decoder improves on the constant majority-label
rule, whose success is $\max(\alpha_X,1-\alpha_X)$.
The success of any fixed rule changes by at most
the total variation distance. Optimizing over rules
gives the prediction assertion.
\end{proof}

\section{A finite illustration and the scope of the results}\label{sec:finite}

\subsection{The quartic Liouville label on dyadic intervals}
\label{sec:liouville-scales}
Write $M_C(t)=t^{-1}\sum_{n\le t}C(n)$ and set
\[
 B=\frac{196567331}{402653184},\qquad
 a_-=\frac{1-B}{2},\qquad a_+=\frac{1+B}{2}.
\]
There is a set $E\subset\N$ with
$\sum_{X\le T,\,X\in E}X^{-1}=o(\log T)$ such that
\begin{equation}\label{eq:dyadic-bias-bound}
 \limsup_{\substack{X\to\infty\\X\notin E}}
 |\overline C_X|\le B .
\end{equation}
Indeed, the ordinary-average corollary on fixed progressions in
Pouly~\cite{PoulyQuartic}, with $q=1$ and shift zero, bounds the
limsup of $|M_C(X)|$ by $B$ outside a set of logarithmic density zero.
The fixed-ratio isotopy proposition there, applied to the same four
forms at ratio $1/2$, gives $M_C(2X)-M_C(X)=o(1)$ outside another
such set. Take their union for $E$. Replacing the two endpoints
in the dyadic sum costs at most $2/X$, so
\[
 2\alpha_X-1=\overline C_X
   =2M_C(2X)-M_C(X)+O(X^{-1})
   =M_C(X)+o(1)\qquad (X\to\infty,\ X\notin E).
\]
This establishes \eqref{eq:dyadic-bias-bound} for the uniform dyadic
catalogue and fixes the permitted scales before the panel is drawn.

On these scales all limit points of $\alpha_X$ lie in $[a_-,a_+]$.
In the subcritical regime \eqref{eq:baseline} therefore gives
$\Pred_{\Pi,X}\le a_++o_{\Prob}(1)$, with $a_+\simeq0.74409$.
At critical load $\rho>0$, pass to a subsequence on which
$\alpha_X\to\alpha$. Each of the two limiting mark intensities in
Theorem~\ref{thm:poisson} then lies in $[\rho a_-,\rho a_+]$.
More precisely, let $F_\rho(u)$ be the right-hand side of
\eqref{eq:predict} with $\alpha=u$. Conditioning on the total
$m=Z_++Z_-\sim\Pois(\rho)$ gives
\[
 F_\rho(u)=\frac12+\frac{e^{-\rho}}{2\rho}
   \sum_{m=1}^{\infty}\frac{\rho^m}{m!}
       \E\bigl|2\,\operatorname{Bin}(m,u)-m\bigr|.
\]
For fixed $m$ the expectation is a symmetric polynomial in $u$
whose Bernstein coefficients $|2j-m|$, $0\le j\le m$, form a convex
sequence. Its second derivative is $m(m-1)$ times a Bernstein
average of their second differences when $m\ge2$. Hence $F_\rho$
is convex and symmetric, and the admissible limits satisfy
\[
 F_\rho(1/2)\le F_\rho(\alpha)\le F_\rho(a_+).
\]
At unit load the limiting success is thus between $0.8368350$ and
$0.8766688$ on these subsequences. The bounds follow by retaining
$m\le18$ in the series. Since the expectation is at most $m$, the
omitted part at $\rho=1$ is at most $19/(36\cdot18!)$; the
supplement implements the rational interval calculation.
Attainment of either extremal prediction value would require additional
information about the limit points of $\alpha_X$.

\subsection{Finite-panel measurements}

Table~\ref{tab:finite} illustrates the distinction between the
three decision quantities. For each displayed value of $X$,
we set $Y=\lfloor(\log X)^4\rfloor$ and draw the indicated
number of distinct-prime panels from \eqref{eq:bank}.
The labels are the exact Liouville products $C(n)$.
All entries are averages of exact finite-panel counts;
the common erasures are retained.

\begin{table}[htbp]
 \centering
 \small
 \setlength{\tabcolsep}{5pt}
 \begin{tabular}{rrrrrrr}
 \toprule
 $X$ & $k$ & Panels & $\rho_X$ &
 $\Id_{\Pi,X}$ & $\Uniq_{\Pi,X}$ & $\Pred_{\Pi,X}$\\
 \midrule
 $2^{14}$ &4&16&0.25&0.884903&0.779179&0.944519\\
 $2^{15}$ &4&16&0.50&0.788101&0.608316&0.901075\\
 $2^{16}$ &4&16&1.00&0.632864&0.368642&0.837325\\
 $2^{17}$ &4&16&2.00&0.433181&0.136527&0.761930\\
 $2^{18}$ &4&16&4.00&0.246308&0.019331&0.693147\\
 $2^{20}$ &5& 8&1.00&0.632652&0.368776&0.837010\\
 \bottomrule
 \end{tabular}
 \caption{Finite-panel averages for the Liouville label.
 The table is an illustration of the observables, with
 no asymptotic error bound inferred from these samples.}
 \label{tab:finite}
\end{table}

\paragraph{Code and data availability.}
The PDF on \href{https://doi.org/10.5281/zenodo.24443281}{Zenodo}
includes the embedded attachment \nolinkurl{quadratic_probes_data.zip}.
Its files are also in the source archive available from the same record.
The package contains \texttt{verify\_probes.py} and its reference
output \texttt{verification\_results.json}, recording the prime
populations, all 88 sampled panels, exact counts, label proportions
and sampling variability. The calculation uses seed $20261121$,
Python~3.12.14 and NumPy~2.3.5. From the extracted directory run
\begin{verbatim}
python verify_probes.py --output results.json
python compare_results.py verification_results.json results.json
python critical_bounds.py
\end{verbatim}
The comparator requires exact equality for prime populations, sampled
panels, counts, parameters and checks. It allows up to eight units in
the last place for summaries and Poisson benchmarks, and reports
platform and timing information separately. An independent rerun
reproduced every panel and all discrete results.
The calculation compares residue-table symbols with
Euler's criterion and a prime-power Liouville sieve
with independent trial factorization. It also checks
the Pell identity \eqref{eq:quarticpell} and both
kernel injections on a finite range. These checks
support reproducibility of the illustration; the
asymptotic conclusions follow from the preceding
proofs.

At $X=2^{20}$ the measured dyadic label bias is
$\overline C_X=-0.000789642333984375$, and the
average erased-origin fraction is approximately
$0.000729$. The small finite bias explains why
the balanced comparison is informative at this
scale. It gives no conclusion about the limiting
bias.

The proof identifies the arithmetic features
needed for this observation problem: uniform
fibres for products of forms, separation when
all four classes are prescribed, and control
of zero-rank additions. A different family of
forms would require these properties to be
checked again. Counting the output letters alone
does not establish a reconstruction threshold.
The large-sieve proof uses
$\log\log X=o(\log Y)$ in the growing-moment
large-sieve estimate; it does not cover every
fixed polylogarithmic range treated by the Dirichlet zero theorem.

The reconstruction statements are about the
information in the observations. An exhaustive
dictionary search is allowed throughout, and
no algorithm polynomial in $\log X$ is supplied.
For the label $C$, the marked law retains the
actual positive-label proportion. Section~\ref{sec:liouville-scales}
uses separate arithmetic information to bound that proportion on
the indicated scales.

\section*{Statement on AI assistance}

ChatGPT provided mathematical and editorial assistance,
including development and expansion of the arguments,
targeted mathematical checks, reference checks, and
preparation of the source files and computations.
The numerical checks described above are finite
calculations. The proof presented here is a written
proof; no formal verification is claimed.

\end{document}